\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=27mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={From many coefficient lists to all sums of dilates},pdfauthor={Mack Grenfell},pdfsubject={Coefficient sets and small doubling},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries From many coefficient lists\\to all sums of dilates\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 29 December 2026 \enspace $\cdot$ \enspace Revised 30 December\par}
\vspace{13pt}
\small\textbf{Abstract.}
For an integer set $A$ of doubling $K$ and $0<c\le1$, suppose at least $2^{ck^2}$ ordered lists of $k$ unsigned $k$-bit coefficients give a sum of dilates of size at most $K^{Ck}|A|$ after adding $A$. We obtain exponent $O((1+C)k/c)$ for every signed list with $|\lambda_i|\le2^k$. For $k\ge2$ and $\log K\ge k^3$ one subset of size $K^{O(\log k)}$ preserves all the anchored growth ratios within a factor $K^{O(k)}$. This subset result also holds in groups of prime exponent. The unconditional linear bound remains open.\par
\endgroup

\section{How many lists suffice?}
Let $A$ be a finite nonempty subset of an abelian group, $K=|A+A|/|A|$,
$k\ge1$ an integer and $L=2^k$. Write $[M]=\{0,\ldots,M-1\}$ and
\[
 S(v)=\sum_{i=1}^k v_i\cdot A,\qquad b\cdot A=\{ba:a\in A\}.
\]
Each position uses a separate choice in $A$, even for repeated or zero coefficients. Call $v\in[L]^k$ good if
$|A+S(v)|\le |A|K^{Ck}$, where $C\ge0$. Let $G$ count good lists.
\begin{theorem}\label{main}
For every $\lambda\in\mathbb Z^k$ with $|\lambda_i|\le L$ the following implications hold.
\begin{enumerate}
\item In a torsion-free group, for $0<c\le1$,
\[
 G\ge 2^{ck^2}\quad\Longrightarrow\quad |S(\lambda)|\le |A|K^{O_c((1+C)k)} .
\]
\item In any abelian group, for $0<\eta\le1$,
\[
 G\ge 2^{k^2-k^{2-\eta}}\quad\Longrightarrow\quad
 |S(\lambda)|\le |A|K^{O((1+C+1/\eta)k)} .
\]
\end{enumerate}
\end{theorem}
Bukh asks for $|S(\lambda)|\le |A|K^{O(k)}$ without a counting hypothesis
\cite[Question 14]{Bukh}. In either class, a uniform lower bound as above for any fixed allowed parameters would suffice. Conversely, if the exponent $C(k+1)$ works at length $k+1$, put $1$ before each unsigned list. Since $k+1\le2k$, all $2^{k^2}$ lists are good with constant $2C$.
Along integer examples with $K>1$ and $k\to\infty$, suppose
\[
 \frac{\log(|S(\lambda)|/|A|)}{k\log K}\longrightarrow\infty.
\]
Then for every fixed $C\ge0$ only $2^{o(k^2)}$ lists are good. Indeed, for any fixed positive rate, part 1 eventually rules out that rate. The zero list always qualifies.

Lean~4 checks both implications and the padding argument. The sharper dependence in Theorem~\ref{rate} and the subset reductions in Theorems~\ref{boxes} and~\ref{prime} have written proofs.

\newpage
\section{Extracting a set of coefficients}
We use Shannon entropy $h$ in nats and natural logarithms. Put $H=\log |A|$, $d=\log K$, and let $X,X',X_i$ be independent uniform samples from $A$. For independent noise $N$ put
\[
 F_N(a)=h(N+aX)-hN=I(X;N+aX).
\]
All variables have finite support. Adding independent noise decreases this mutual information by data processing. In particular we may bound the cost of several independent summands by adding their separate costs against the same background. Also
\begin{equation}\label{sub}
 F_N(a-b)\le d+F_N(a)+F_N(b).
\end{equation}
Indeed the pair $(N+aX+bX',X+X')$ determines $N+(a-b)X$ and has entropy $H$ given $N,X$. Use subadditivity and $h(X+X')\le H+d$.

Read the good lists from right to left. At a suffix $v$ put
$N_v=X_0+\sum_i v_i X_i$. At the empty suffix we have $hN_v=H$. Prepending $a$ adds $F_{N_v}(a)$ to the entropy. On each path these nonnegative increments sum to at most $Ckd$, since the final support is $A+S(v)$ for the full list $v$. In particular every suffix on a path satisfies $hN_v\le H+Ckd$.

\topic{Counting extensions}
Call an extension cheap if its increment is at most $T$. Suppose at most $t<k$ extensions on each path are expensive. Choose a suffix maximizing the number $b$ of cheap letters in $[L]$ and call their set $B$. We may maximize over all lists with $hN_v\le H+Ckd$, since the counts take finitely many values. Every good path has a cheap edge, so $b\ge1$. Give cheap edges weight $1$ and the others weight $b/L$. The total weight out of a vertex is at most $2b$. Each good path has product weight at least $(b/L)^t$. Thus
\begin{equation}\label{split}
 G(b/L)^t\le (2b)^k,\qquad G\le 2^k L^t b^{k-t}.
\end{equation}
We write $N$ for the chosen noise. If $Cd=0$, every edge on a good path has zero cost, so both choices below still work.

\topic{First hypothesis}
Take $t=\lfloor ck/4\rfloor$, $T=4Cd/c$. More than $t$ expensive edges would exceed the budget. Since $b\ge1$, \eqref{split} gives
$\log_2 b\ge 3ck/4-1\ge ck/2$ for $ck\ge8$.

\topic{Second hypothesis}
Take $t=\lfloor k/2\rfloor$, $T=2Cd$. Then
$(k-t)\log_2(L/b)\le k+k^{2-\eta}$, so $\log_2(L/b)\le2(1+k^{1-\eta})$.

\topic{Returning to sets}
Fix one representing tuple for each $s\in S(\lambda)$. For uniform $s$ independent of the $X_i$, adding $X_i$ to each representative coordinate and recording $\sum_i\lambda_iX_i$ recovers $s$ and all $X_i$. Subadditivity gives
\begin{equation}\label{rep}
 \log|S(\lambda)|\le kd+h(\textstyle\sum_i\lambda_i X_i).
\end{equation}

\newpage
\section{An integer progression lemma}
A common divisor of the differences between two tuples can make a collision more likely. We choose a progression in which such coincidences are rare.
\begin{lemma}\label{int}
Let $n\ge1$ and $B\subset[L]$ satisfy $|B|^n\ge L^8$. There are integers $a,D,M$ with $1\le D<L$, $2\le M\le L$ and multipliers $m_i\in[L]$ such that, for $E=\{e\in[M]:a+De\in B\}$,
\[
 \left|\sum_{i=1}^n m_i\cdot E\right|\ge \frac{LM}{325\cdot3^n}.
\]
\end{lemma}
\begin{proof}
Maximize $|E|^n/M^4$ over all origins, positive steps and lengths $1\le M\le L$. Only finitely many ratios arise. Testing $[L]$ gives $|E|^n\ge L^4 M^4\ge LM$. Hence $E$ has at least two points and $D<L$. By maximality every progression $P$ of length $u$ satisfies
\[
 |E\cap P|^n\le |E|^n (u/M)^4.
\]
Indeed test its image under $e\mapsto a+De$ if $u\le M$, and otherwise use $|E\cap P|\le|E|$.

Fix $y\in E^n$ and choose $x\in E^n$, $m\in[L]^n$ independently and uniformly. Given $v=x-y\ne0$, let $g$ be the gcd of its entries and $q=\max_i |v_i|/g$. Then
\[
 \Pr_m(m\cdot v=0)\le 3^n/(Lq).
\]
To see this, let $u=v/g$. Its entries generate $\mathbb Z$. Realize all $q$ residues modulo $q$ as dot products with $u$, reducing each multiplier into $[q]$. In a coordinate of magnitude $q$ add any element of $[L]$. This gives $Lq$ distinct dot products using shifts in $[2L]^n$, even if $q=1$. Translating the zero fibre by these shifts gives disjoint subsets of $[3L]^n$.

Group the nonzero differences by $t=\lfloor M/q\rfloor\ge1$. Then $g\le t$ and $1/q\le 2t/M$. For fixed $t,g$, each $x_i$ lies in a progression centred at $y_i$ with step $g$ and length $2\lfloor M/t\rfloor+1\le 3M/t$. The probability of this event in all coordinates is at most $(3/t)^4$. Including $x=y$ gives
\[
 \Pr(m\cdot x=m\cdot y)
 \le |E|^{-n}+\frac{3^n}{LM}\sum_{t=1}^M 2t^2(3/t)^4
 \le \frac{325\cdot3^n}{LM},
\]
using $\sum_{t\ge1}t^{-2}\le2$. Average over $y$, then fix $m$ attaining at most the mean. Cauchy--Schwarz bounds the image size below by the reciprocal of the collision probability.
\end{proof}

\newpage
\section{Combining rows of coefficients}
For a row $v$ of length $k$ write
\[
 J(v)=h\left(X_0+\sum_i v_iX_i\right)-H .
\]
If all its entries lie in $(B-B)\cup\{0,1\}$ then
\begin{equation}\label{bracket}
 J(v)\le Ckd+k(d+2T).
\end{equation}
Indeed, add independent copies of the other summands of $N$ to the fresh $X_0$. Each entry now costs at most $d+2T$ by \eqref{sub} and diminishing increments, since $F_N(0)=0$ and $F_N(1)\le d$.

\topic{Adding a row}
For any rows $a,b$ of the same length and any integer $z$,
\begin{equation}\label{rows}
 J(a+zb)\le J(a)+F_{X_0}(-z)+J(b).
\end{equation}
Let $U=\sum a_iX_i$ and $V=\sum b_iX_i$ use the same inputs. With a fresh independent $Y$ of law $X$, record
\[
 X_0+U-zY,\qquad V+Y .
\]
Together they determine $X_0+U+zV$ and retain entropy $H$ given $X_0$ and the inputs. Apply subadditivity and bound the cost of $-zY$ by diminishing increments. This charges the multiplier only once for the entire row.

For $|z|\le L^2$ we use $F_{X_0}(-z)\le1000kd$. This follows from Bukh's Theorem~3 \cite{Bukh} by bounding entropy by log support size. Lean uses the one-entry case of \eqref{short} below with $2k+1$ bits, $j=0$ and $u=\log2$. For $ck<8$ we can therefore bound $J(\lambda)$ by $1000k^2d\le(8000/c)kd$.

\topic{Proof of part 1}
Suppose $ck\ge8$ and take $n=\lceil16/c\rceil$. Apply Lemma~\ref{int} to the first alphabet and put $S=\sum_j m_j\cdot E$. Choose a maximal family of disjoint translates $w+S$ with centres $w$ in $[-L,L]\cap\mathbb Z$. Their union lies in $[-L,nLM+L]$, so the set $W$ of centres has size at most $(n+3)325\cdot3^n$. Maximality gives
\[
 \lambda_i=w_i+\sum_j m_j(e_{ij}-e'_{ij}),\qquad
 w_i\in W,\quad e_{ij},e'_{ij}\in E .
\]
Multiply by $D$. Each $D(e_{ij}-e'_{ij})$ belongs to $B-B$. For each $w\in W$ use one further row $(\mathbf1_{\{w_i=w\}})_i$ with multiplier $Dw$.

From the zero row, apply \eqref{rows} and \eqref{bracket} at most $s=n+(n+3)325\cdot3^n$ times. Multiplication by $D$ is injective, so $h(\sum_i\lambda_iX_i)=h(\sum_iD\lambda_iX_i)\le H+J(D\lambda)$. By \eqref{rep} a valid exponent in part 1 in both cases is
\[
 \big[1+8000/c+s(1002+8/c)\big](1+C)k .
\]
Only injectivity of the positive dilations below $L$ is needed.\hfill$\square$

\newpage
\section{Avoiding division in the group}
\topic{Proof of part 2}
Use the second alphabet and put $R=2^{\lceil6k^{1-\eta}\rceil}$. Then $|B|R>2L$. We seek two shared multipliers $|m|,|p|\le2L$ such that
\[
 \lambda_i=b_i-c_i+mx_i+py_i,\qquad b_i,c_i\in B,\quad |x_i|,|y_i|\le R+2 .
\]
If $R\ge L$, take $m=1$, $p=0$, $b_i=c_i$, $x_i=\lambda_i$ and $y_i=0$.

Otherwise take a prime $L<p\le2L$ by Bertrand's postulate. For each $m$ modulo $p$, map the $N=|B|R$ points $(b,j)$ of $B\times[R]$ to $b+mj$ modulo $p$. Two distinct points collide for at most one $m$ since both coordinates are in $[p]$. Summing the ordered collision counts over $m$ gives at most
$Np+N(N-1)<2N^2$. Some $m$ therefore gives an image of size greater than $p/2$ by Cauchy--Schwarz.

The difference set of this image is the full group. Represent $m$ in $[p]$ and take $x_i$ to be the difference of the two indices. The residual is a multiple of $p$ of magnitude at most $2L+pR$, as required. These equalities hold over the integers before acting on the group.

\topic{Short rows}
Let $r,j$ be nonnegative integers with $k\le2^j$. For a row $v$ of length $k$ with $|v_i|<2^r$ and any $u>0$, the entropy estimate behind \cite[Theorem 3]{Sharp} gives
\begin{equation}\label{short}
 J(v)\le\left(40k+\frac{3kj}{u}+(6j+42r)e^u\right)d.
\end{equation}
This is \texttt{Many.entropy} in the Lean source of \cite{Sharp}. The independent $X_0$ is already included. For $x,y$ take $r=\lceil6k^{1-\eta}\rceil+2$, $j=\lceil\log_2(2k)\rceil$ and $u=\tfrac12\eta\log(2k)$. Writing $s=2k$, we have $j\le4\log s\le8\sqrt s$ and $r\le9s^{1-\eta}$. Thus $je^u\le16k$, $re^u\le18k$ and $3kj/u\le24k/\eta$. Each short row costs at most $10000kd/\eta$. Apply \eqref{bracket} to $(b_i-c_i)_i$ and \eqref{rows} twice. With \eqref{rep} this gives exponent $22000(1+C+1/\eta)k$.\hfill$\square$

\topic{Comparing bounds}
Bush and Zhao \cite{BZ} group binary digits. Here a set of good lists gives a common alphabet. The sufficient counts are still hypotheses. Without them, for each fixed $\beta>0$, the exponent is $O((1+\beta)k)$ if $\log K\le k^\beta$ by \cite{Cover}. The optimized estimate of \cite{Sharp} gives $(1/\log 2+o(1))k\log k/\log\log k$ uniformly in $K$. We make no improvement to that unconditional exponent.

\newpage
\section{The cost of a small rate}\label{sec:rate}

\begin{theorem}\label{rate}
In a torsion-free abelian group, if $0<c\le1$ and $G\ge2^{ck^2}$, then for every list with $|\lambda_i|\le L$,
\[
 |S(\lambda)|\le |A|K^{O((1+C)k/c)}.
\]
The implied constant is absolute.
\end{theorem}

\begin{proof}
If $ck<128$, use the single-entry estimate $k$ times, then \eqref{rep}. If $K=1$, use Theorem~\ref{main}. Assume $ck\ge128$ and $d>0$.

\topic{Choosing the threshold}
At each suffix of a good list rank the $L$ letters by increasing entropy increment, breaking ties arbitrarily. Give the edge of rank $r$ weight $1/(2r^2)$, starting at rank one. The total outgoing weight is at most one. Some good path has product at most $2^{-ck^2}$, so on that path
\[
 \sum\log_2 r\ge (ck^2-k)/2\ge ck^2/4.
\]
The increments $T$ there satisfy $\sum(1+C+T/d)\le(1+2C)k$.
Choose an edge with
\[
 u:=k^{-1}\log_2 r\ge\frac{c}{8(1+C)}(1+C+T/d).
\]
Use its suffix noise and the first $r$ letters as $B$. Thus \eqref{bracket} holds, and $n=\lceil8/u\rceil\le9/u\le k$ satisfies $|B|^n\ge L^8$.

\topic{Repairing two short rows}
Take $a,D,M,E,m_j$ from Lemma~\ref{int} and put $S=\sum_j m_j\cdot E\subset[0,nLM]$. Choose a prime $2nLM<p<4nLM$ and put $R=\lceil2p/|S|\rceil\ll n3^n$. By the field argument in the proof of part~2 of Theorem~\ref{main}, some $z\in[p]$ makes $S+z\cdot[R]$ cover more than half of the residues modulo $p$. If $R\ge p$ take $z=1$. Taking differences and lifting to the integers gives
\[
 D\lambda_i=\sum_j m_jD(e_{ij}-e'_{ij})+Dz x_i+Dp y_i,
 \qquad e_{ij},e'_{ij}\in E,\quad |x_i|,|y_i|\le R+2.
\]
Indeed the residual before multiplication by $D$ has magnitude at most $L+nLM+pR$.

By Bukh's Theorem~3, $F_{X_0}(b)\ll(1+\log(1+|b|))d$. All multipliers have $O(k)$ bits, since $Dp<4nL^3$. The two correction rows have $O(n)$ bits per entry, so $J(x)+J(y)\ll knd$ by Bukh's Theorem~3 and diminishing increments. The other $n$ rows use $B-B$. By \eqref{rows} and \eqref{bracket},
\[
 J(D\lambda)\ll nkd(1+C+T/d)\ll (1+C)kd/c.
\]
Now use injectivity and \eqref{rep}.
\end{proof}

With the earlier threshold $T=4Cd/c$ and $n=\lceil16/c\rceil$, the same repair already gives $O(k/c+Ck/c^2)$. Choosing the threshold and the number of rows together saves a factor $1/c$ in the term involving $C$.
\newpage
\section{One subset for every list}\label{sec:subset}
Write $K_E=|E+E|/|E|$ for a finite nonempty set $E$ and put
\[
 S_E(a)=\sum_i a_i\cdot E,\qquad Q_E(a)=\frac{|E+S_E(a)|}{|E|}.
\]
The extra copy of $E$ makes the quotient one on the zero list. We compare these quotients simultaneously.

\begin{theorem}\label{boxes}
Let $k\ge2$, $A\subset\mathbb Z$ finite and nonempty, $K=K_A$ and $\log K\ge k^3$. There is a nonempty $B\subset A$ with
\[
 K\le K_B\le K^{O(1)},\qquad |B|\le K_B^{\log_2(4k)}
\]
such that for every $\lambda\in\mathbb Z^k$ with $|\lambda_i|\le 2^k$,
\[
 |\log Q_A(\lambda)-\log Q_B(\lambda)|\ll k\log K .
\]
The constants are absolute.
\end{theorem}

\begin{corollary}\label{test}
For the integers, Bukh's bound is equivalent to the existence of fixed $0<c\le1$ and $C\ge0$ such that, whenever
\[
 k\ge2,\qquad \log K_A\ge k^3,\qquad |A|\le K_A^{\log_2(4k)},
\]
at least $2^{ck^2}$ lists $v\in[2^k]^k$ satisfy $Q_A(v)\le K_A^{Ck}$.
\end{corollary}
\begin{proof}
In the forward direction use length $k+1$ as before. For the reverse direction, $k=1$ is immediate and $\log K_A<k^3$ follows from \cite[Corollary 2]{Cover}. Otherwise use the test on $B$ from Theorem~\ref{boxes}. Append a zero to each good list and use Theorem~\ref{main} at length $k+1$ with rate $c/4$, since $ck^2\ge c(k+1)^2/4$. Apply the conclusion to $(\lambda,1)$ to bound $Q_B(\lambda)$, then transfer to $Q_A(\lambda)$.
\end{proof}

Both statements extend to torsion-free abelian groups. On the finitely generated free abelian group spanned by $A$ take an integer linear form separating the points of $A$, $A+A$ and all the indicated sums, including the anchored sums. Evaluate the coordinate vector against successive powers of a sufficiently large integer. Pull the subset back under this map.

The proof uses a cyclic model in the spirit of Ruzsa's modelling lemma \cite[Theorem 7.7.3]{Zhao}. We need an inverse map defined on the whole cyclic group with few possible errors in addition. A random box in that group detects the growth of every list. When a matrix of differences loses rank we use a shorter coefficient list. This is where the unbalanced estimate in \cite{Sharp} enters.

\newpage
\subsection{From sums to errors of addition}
For lists of finite nonempty sets $U_i,V_i$ we use
\begin{equation}\label{transfer}
 \left|\sum_i a_i\cdot U_i\right|\le
 \left|\sum_i a_i\cdot V_i\right|\prod_i\frac{|U_i+V_i|}{|V_i|}.
\end{equation}
Choose one representation of each output on the left. Add arbitrary $v_i\in V_i$ to the selected coordinates and record $\sum a_i v_i$ as well. These records recover the output, hence the chosen representation and all $v_i$.

Put $d=\log K$ and $M=K^{64}$. Choose a prime $16K^{12}|A|\le p\le32K^{12}|A|$ by Bertrand's postulate and write $H_0=\mathbb F_p$. There is a map $\pi:\mathbb Z\to H_0$ injective on $3A-3A$ with $\pi(x+y)-\pi(x)-\pi(y)\in\{0,1\}$. Indeed, Pl\"unnecke--Ruzsa gives $|6A-6A|\le K^{12}|A|$, where $jA$ denotes an ordinary repeated sum. For uniform $\theta\in\mathbb R/\mathbb Z$, each nonzero integer $z$ has $\theta z$ uniform. A union bound gives a choice with $\|\theta z\|_{\mathbb R/\mathbb Z}>2/p$ for all nonzero $z\in6A-6A$. Take $\pi(x)=\lfloor p\{\theta x\}\rfloor\bmod p$.

Take a maximal disjoint family $t+\pi(A)$ with $0$ among the centres $T$. Here $|T|\le p/|A|$, since $\pi$ is also injective on $A$. Every $u\in H_0$ is $t+\pi(a)-\pi(b)$ for such a centre and $a,b\in A$. Choose $f(u)=a-b$, taking $f(0)=0$. Thus
\[
 u=\pi(f(u))+e_u,\qquad e_u\in T+\{0,1\}.
\]
Each fibre has size at most $2|T|$, so $|f(H_0)|\ge|A|/2$. For $c=f(u)+f(v)-f(u+v)$, comparing the two sums under $\pi$ gives $\pi(c)\in T-T-T+\{-3,\ldots,2\}$. By injectivity on $3A-3A$ the defect set $D$ of all such $c$ has size at most $6|T|^3\le M$.

For any row $a$ of length $s$ define
\[
 Y_a(x)=\sum_i a_i f(x_i)-f\left(\sum_i a_i x_i\right),\qquad
 R_a=|Y_a(H_0^s)|.
\]
The graph $\Gamma=\{(u,f(u)):u\in H_0\}$ has doubling at most $M$. The set $S_\Gamma(a)-\Gamma$ contains all $(0,Y_a(x))$, so $|S_\Gamma(a)-\Gamma+\Gamma|\ge pR_a$. For $0\le s\le k$ and $|a_i|\le 2^k$, the radix bound of \cite[proof of Theorem 2]{Sharp} gives
\begin{equation}\label{rad}
 R_a\le M^{O(k)+3s\lceil\log_2(2k)\rceil}.
\end{equation}
Indeed the exponent for $s+2$ coefficients is $k+1+13\sqrt{(s+2)(k+1)}+(76+3\lceil\log_2(s+2)\rceil)(s+2)$. The strict bit height $k+1$ includes both signed endpoints.

\newpage
\subsection{Comparing the two counts}
For a full row $\lambda$ we have
\begin{equation}\label{model}
 |\log Q_A(\lambda)-\log R_\lambda|\ll kd .
\end{equation}
In one direction use \eqref{transfer} with input sets $A$ and comparison sets $f(H_0)$, including the anchor. Each ratio is at most $2K^3$ by $|2A-A|\le K^3|A|$. The anchored sum on $f(H_0)$ lies in $Y_\lambda(H_0^k)+f(H_0)+D$, of size at most $R_\lambda p M$.

Conversely consider $S_\Gamma(\lambda)-\Gamma+\Gamma$. Given the second coordinate $z=\sum a_i f(u_i)$ with $a=(\lambda,-1,1)$, the first coordinate differs from $\pi(z)$ by
\[
 \sum_i a_i e_{u_i}+w\pmod p,\qquad |w|\le1+\sum_i|a_i|.
\]
This follows by lifting the floors to real numbers before reducing modulo $p$. There are at most $(2|T|)^{k+2}(3+2\sum |a_i|)=K^{O(k)}$ possible differences. In \eqref{transfer} for the second coordinate use comparison sets $A$ for the original entries and $-A,A$ for the last two. All ratios are at most $K^3$. This gives at most $K^{O(k)}|S_A(\lambda)+2A|$ values. By \eqref{transfer}, comparing the input $2A$ with $A$ and each other input with itself, this last sumset has size at most $K^{k+3}|A|Q_A(\lambda)$. Divide by $p$ to get \eqref{model}.

\subsection{A random box}
Take $N=(2k)^{16}$ and $m=\lceil\log M\rceil$. If $|A|\le N^{2m}$ set $B_0=A$ and go directly to the thinning step below. For now assume $|A|>N^{2m}$, so $p>N$. For $t\in H_0^m$ write $P_t=\{b\cdot t:b\in[N]^m\}$, using a dot product. We will find one $t$ for which
\begin{equation}\label{box}
 |P_t|=N^m,\qquad |Y_\lambda(P_t^k)|\ge R_\lambda K^{-O(k)}
\end{equation}
for every row under consideration.

Fix a row and abbreviate $Y=Y_\lambda$, $R=R_\lambda$. The defect $Y(x)+Y(y)-Y(x+y)$ belongs to $E=S_D(\lambda)-D$, with $|E|\le M^{k+1}$. For any subspace $V\le H_0^k$ a fibre of $Y$ on $V$ occupies at most the fraction $|E|/|Y(V)|$. Indeed, translate the fibre by one representative in $V$ per output on $V$. Each point lies in at most $|E|$ of these translates by the defect identity.

Let $t$ be uniform and take two independent $k\times m$ matrices $U,U'$ with iid uniform entries in $[N]$, independent of $t$. Given $t$, the outputs $Y(Ut)$ and $Y(U't)$ are independent with the same law. By Cauchy--Schwarz
\[
 C_\lambda(t):=\Pr(Y(Ut)=Y(U't)\mid t)\ge 1/|Y(P_t^k)|.
\]

\newpage
\subsection{How much can a rank loss cost?}
Now condition on $U,U'$ instead. A collision forces $Y((U-U')t)\in E$. The vector $(U-U')t$ is uniform on the column space $V$ of $U-U'$. Hence the conditional collision probability is at most $|E|^2/|Y(V)|$.

Write $r=k-\dim V$. Choose $k-r$ coordinates onto which $V$ projects bijectively. The remaining coordinate subspace $W$, supported on a set $J$ of size $r$, satisfies $V+W=H_0^k$. Since $f(0)=0$, the image of $W$ under $Y$ is the image for the shorter list $\lambda_J$. Therefore
\[
 R\le |Y(V)| R_{\lambda_J}|E|.
\]
By \eqref{rad} the conditional collision probability is at most $M^{O(k)+3r\lceil\log_2(2k)\rceil}/R$.

The probability of this rank loss is at most
\[
 \binom kr N^{-r(m-k+r)}.
\]
Indeed choose $k-r$ rows spanning the row space and expose them. In their span a vector is determined by at most $k-r$ coordinates. Each remaining row has independent entries with individual atoms at most $1/N$, since $N<p$. After exposing the determining coordinates, at least $m-k+r$ independent entries are prescribed. This works also for rank zero.

We have $m-k\ge(\log M)/2$ and $8\log(2k)\ge3\lceil\log_2(2k)\rceil$ for $k\ge2$. Thus $N^{m-k}\ge M^{3\lceil\log_2(2k)\rceil}$. Summing over ranks gives
\[
 \mathbb E_t C_\lambda(t)\le 2^k M^{O(k)}/R_\lambda .
\]
There are $(2^{k+1}+1)^k=K^{O(k)}$ rows since $d\ge k^3$. By Markov's inequality applied to $\sum_\lambda R_\lambda C_\lambda(t)$, with probability at least $3/4$ all rows satisfy $C_\lambda(t)\le K^{O(k)}/R_\lambda$. The chance of any collision in the box map is at most $N^{2m}/p<1/4$. This proves \eqref{box}.

\subsection{Returning to a subset}
Take $F=f(P_t)$ with \eqref{box}. We have
\[
 N^m/(2|T|)\le |F|\le N^m,\qquad |F+F|\le 2^m MN^m.
\]
Indeed $F+F\subset f(P_t+P_t)+D$. Since $|F-A|\le K^3|A|$, some translate of $A$ meets $F$ in a set $F_0$ of size at least $|F|/K^3$, by counting pairs. Translate $F_0$ back to $A$ to obtain $B_0$. Both $F$ and $B_0$ have doubling at most $K^{O(1)}$.

For each row the sums $\sum_i\lambda_i x_i$ on $P_t^k$ have at most $(1+2k2^kN)^m=K^{O(k)}$ values by counting the coefficients of $t$. Thus $|S_F(\lambda)|\ge R_\lambda K^{-O(k)}$ by \eqref{box}. Also
\[
 F+S_F(\lambda)\subset Y_\lambda(P_t^k)+f(P_t+S_{P_t}(\lambda))+D.
\]
The middle set has at most $(1+2(1+k2^k)N)^m=K^{O(k)}$ elements. Hence $|\log Q_F(\lambda)-\log R_\lambda|\ll kd$, as $\log|F|\ll d\log(2k)$. Applying \eqref{transfer} both ways with $F,F_0$ costs only $O(kd)$ in the log quotients. Translation preserves sizes. Thus $B_0$ has the required comparison by \eqref{model}.

\subsection{Thinning and the actual doubling}
Write $u=\log_2(4k)\ge3$. In both branches we have $n=|B_0|\le N^{2m}\le K^{2080\log(2k)}$, since $m\le65d$. If $B_0=A$ and $n\le K^u$ we are done. In the box branch we have $n\ge N^m/(2|T|K^3)> K^u$. Thus it remains to handle
\[
 K<t:=n^{1/u}\le K^{2080}.
\]
Choose $s=\lfloor n/(2t)\rfloor\ge n^{2/3}/4$. A uniform $s$-subset has expected additive energy at most
\[
 n^3(s/n)^4+6n^2(s/n)^3+16n^2(s/n)^2+n(s/n)\le 2s^4/n .
\]
For four distinct entries use at most $n^3$ additive quadruples. With three distinct entries specify the repeated pair, its value and one other value, then solve for the fourth entry. With two distinct entries use at most sixteen patterns. Each fixed set of $j$ entries is retained with probability at most $(s/n)^j$. For the last inequality divide by $s^4/n$. The error is $6/s+16n/s^2+n/s^3<1$ since $n>K^3\ge e^{24}$.

Cauchy--Schwarz gives an $s$-subset $B$ with $|B+B|\ge n/2$, hence $K_B\ge n/(2s)\ge t>K$. Also $K_B\le(n/s)K_{B_0}\le 4tK_{B_0}\le K^{O(1)}$, and $|B|\le n=t^u\le K_B^u$. Applying \eqref{transfer} again in both directions costs $O(kd)$ in the log quotients. This proves Theorem~\ref{boxes}.\hfill$\square$
\section{Groups of prime exponent}
\begin{theorem}\label{prime}
Theorem~\ref{boxes} also holds for subsets of abelian groups of prime exponent, uniformly in the prime. For this class and each fixed $0<\eta\le1$, Bukh's bound is equivalent to the test of Corollary~\ref{test} with the threshold $2^{k^2-k^{2-\eta}}$ in place of $2^{ck^2}$ and only $C$ to be chosen.
\end{theorem}

\begin{proof}
Work in the finite vector space generated by $A$ over $\mathbb F_\ell$, for a prime $\ell$. Retain $d,M,m,N$ from Section~\ref{sec:subset}. If $|A|\le N^{2m}$ apply the thinning step directly. Assume $|A|>N^{2m}$ for the remaining subset assertion.

If $\ell<N$, reduce the coefficients modulo $\ell$. The bound \eqref{short} with $r=\lceil\log_2 N\rceil$ and $u=\frac12\log(2k)$ gives $J\ll kd$ for this list. Apply \eqref{rep} to the list with a $1$ appended to get $\log Q_A\ll kd$. Take a uniform subset of size $s=\lceil100K\rceil$. The same energy calculation as above with $n=|A|$ gives expected energy at most $20s^2$. Some such subset $B$ therefore satisfies $K_B\ge s/20\ge K$. The remaining claims follow from $K_B\le s$ and $Q_B\le s^k$.

Suppose $\ell\ge N$. Put $Z=K^{12}|A|$, $a=\lfloor\log_\ell Z\rfloor$, $v=Z/\ell^a$. We construct $\pi$ into a product $H_0$ of at most two vector spaces over possibly different prime fields. Start with $a$ independent uniform linear forms over $\mathbb F_\ell$. If $v\ge\ell/16$, append one more. The expected number of nonzero points of $6A-6A$ killed by all the forms is at most $v/\ell<1$, so some choice suffices.

If $v<\ell/16$, take a prime $32Nv\le q\le64Nv$ and append instead
\[
 x\longmapsto\lfloor q\{L_0(x)/\ell\}\rfloor\bmod q,
\]
where $L_0$ is a fresh uniform linear form and its value is represented in $[\ell]$. For a nonzero $z$ the probability of $\|L_0(z)/\ell\|_{\mathbb R/\mathbb Z}\le1/q$ is at most $2/q+1/\ell$. The expected number of such points of $6A-6A$ killed by the first $a$ forms is at most $v(2/q+1/\ell)<1$. Choose the forms so there is no such nonzero point.

In both cases the map is injective on $3A-3A$ and on $A$, and
\[
 Z\le |H_0|\le64NZ.
\]
The only possible rounding is in the last coordinate. Hence the construction of $f$ and \eqref{model} apply with $|H_0|$ in place of $p$. In particular $|T|\le64NK^{12}$ and $6|T|^3\le M$, since $N\le K^3$. For an entirely linear map the rounding errors are zero.

For the random box use independent uniform generators in $H_0$ as before. A collision of distinct box points has probability $1/|H_0|$ since their difference has some nonzero coefficient of magnitude less than $N$ and every field has size at least $N$. For the matrix $U-U'$, take $r$ to be the larger of the rank losses in the two fields, or the sole loss for a single field. The image of the matrix on $H_0^m$ is a subgroup $V$ on which the output is uniform. For each field choose the omitted coordinates as before. Their union $J$ has size at most $2r$, and adjoining the coordinate subgroup supported on $J$ to $V$ gives all of $H_0^k$. The fibre argument used only addition. Thus the collision bound has $6r$ in place of $3r$ in the exponent, while a union bound gives rank-loss probability at most $2\binom kr N^{-r(m-k+r)}$. We still have
\[
 (m-k)\log N\ge 6\lceil\log_2(2k)\rceil\log M,
\]
since $m-k\ge(15/16)\log M$ and $\lceil\log_2(2k)\rceil\le(3/2)\log_2(2k)$. This proves \eqref{box} in the new setting. The rest of the argument, including the energy estimate, is unchanged. In particular a repeated pair in a three-value quadruple still leaves the last singly occurring entry with coefficient $1$ or $-1$.

For the counting consequence append a zero as in Corollary~\ref{test}. Use parameter $\eta/2$ at length $k+1$ since $2k+1+k^{2-\eta}\le(k+1)^{2-\eta/2}$ for all sufficiently large $k$. The finitely many smaller lengths follow from Bukh's Theorem~3. The converse again uses the extra coefficient $1$.
\end{proof}

\topic{Verification and authorship}
OpenAI Codex, directed by Mack Grenfell, developed the arguments, wrote this paper and formalized Theorem~\ref{main} in \href{https://github.com/macklpgr/dilate-list-reduction}{Lean 4}. Theorems~\ref{rate}, \ref{boxes} and~\ref{prime} and Corollary~\ref{test} have written proofs only. Other Codex agents checked the reasoning. No person has verified the proofs. This preprint has not been peer reviewed.

\end{document}